\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
 pdftitle={A locally realizable Picard symmetry on the projective line in characteristic two has a nonzero global obstruction},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\PP}{\mathbb P}
\newcommand{\HH}{\mathbb H}
\newcommand{\cE}{\mathcal E}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Prim}{Prim}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Sq}{Sq}
\DeclareMathOperator{\Sym}{Sym}
\title{A locally realizable Picard symmetry on the projective line in characteristic two has a nonzero global obstruction}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle

\begin{abstract}
On the big fppf site of the projective line over \(\F_2\), a homomorphism
from a finite locally free group of rank eight to the additive group
occurs Zariski locally as the self-symmetry of a Picard stack and has
nonzero transgression in global \(\Ext^3\). Over affine bases in
characteristic two, we characterize the realizable symmetries for finite
locally free groups of additive type with quasi-coherent coefficients
by the image of Frobenius on primitive functions. In characteristic
\(p\) the same map computes the first exceptional edge in degree
\(2p-2\). When \((p-1)!\) is invertible, affine Ext vanishes in
degrees \(1<i<2p-2\) for every finite locally free commutative
group and every quasi-coherent coefficient module.
Over quasi-compact bases with \(2\) invertible, global \(\Ext^2\) vanishes
for all finite locally free commutative groups and all such coefficients
exactly when every positive-characteristic prime fibre is affine.
\end{abstract}

\section{Two questions about abelian sheaves}

Can every map \(q:M\to {}_2N=\ker(2:N\to N)\) of abelian sheaves
on a topos be realized as the self-symmetry of a Picard stack with
specified \(\pi_0=M,\ \pi_1=N\)?
Hua poses this question in \cite[Problem 10, pp.~449--450]{Hua},
tracing it to Grothendieck and recording the withdrawal of an argument
for universal vanishing.

Matas Danilaitis answers it in the negative, in the paper \emph{Not every
symmetry invariant comes from a Picard stack: on a claim of Grothendieck}
(2026). According to the description of its programs \cite{Dan}, dated
17 November 2026, the paper shows that the claim fails on the
classifying topos of \(\F_2\)-vector spaces and on classifying topoi of
finite groups, and computes the obstruction in
\(H^3(\GL_n(\Z/4),M_n(\F_2))\) for \(n\le3\). We know the paper only
through this description.

Here a Picard stack is symmetric monoidal,
with invertible objects and arrows. Its self-symmetry sends the class
of \(X\) to the symmetry on \(X+X\), viewed by translation as an
automorphism of the unit. We allow this automorphism to be nontrivial,
as in \cite[\S1.8, pp.~26--27]{B94}.

On the fppf site over \(\F_2\), the inclusion \(\alpha_2\to\Ga\) is not
the self-symmetry of any Picard stack with \(\pi_0=\alpha_2\) and
\(\pi_1=\Ga\). We shall also exhibit a map
which is realizable on both standard charts of \(\PP^1_{\F_2}\)
and fails to be realizable on their union. The obstruction is
the absence of a \emph{global} lift through a map of vector bundles.
For the universal \(\F_2\)-vector space, the test case suggested by Hua,
which lives on the first of the topoi treated by Danilaitis, we compute
the nonzero differential on a category of just three vector spaces.

The relevant differential comes from reduced integral chains on
Eilenberg--Mac Lane spaces. The same chains enter a second question
of Hua \cite[Problem 4, pp.~442--443]{Hua}. When \(2\) is invertible,
does fppf \(\Ext^2(G,M)\) vanish for every finite locally free
commutative group scheme \(G\) and every quasi-coherent \(M\)?
We write \(W(P)\) for the abelian sheaf attached to a quasi-coherent
module \(P\), so that
\[
 W(P)(T)=\Gamma(T,f^*P)\qquad(f:T\longrightarrow S).
\]
Thus \(W(P)\) is Hua's coefficient \(M\) in Problem 4. In Problem 10
we take \(M=G,\ N=W(P)\) for the geometric examples. All Ext groups
are taken in abelian sheaves, including in positive characteristic.
We work on the big fppf site unless another site is specified.

Breen's field calculation \cite[Proposition 1, p.~347]{B75}
lets us pass from geometric fibres to arbitrary coefficients by
splitting a complex of finite projective modules. We first give
the resulting local and global answers. At the end of the vanishing
range a new homology group enters. For groups of additive type
we compute its edge map by comparing polynomial cochains with
cochains of elementary abelian groups. At \(p=2\) the map is
also doubling in an extension attached to a Picard stack.
This identifies the realizability criterion directly, without
requiring a classification of Picard stacks by simplicial cohomology.

\paragraph{Acknowledgements.}
We thank Michel Hua for Problems~4 and~10 \cite[pp.~442--443, 449--450]{Hua}.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{notes} gave the affine and global vanishing arguments, the extension attached to a symmetry and the finite diagram calculation.
GPT-6.3 Astra supplied the Frobenius calculation, the projective line construction and the bar complex proof for that diagram.
No human has checked the proofs.

\section{The vanishing range and the prime fibres}

\begin{theorem}\label{van}
Let \(p\) be an odd prime, put \(d=2p-2\), and suppose \((p-1)!\)
is invertible on a scheme \(S\). Let \(G/S\) be finite locally free
and commutative, and let \(P\) be quasi-coherent. For \(1<i<d\),
\[
 \Ext^i(G,W(P))=0\quad\text{if \(S\) is affine}.
\]
The corresponding sheaf Ext vanishes on every \(S\).
If \(S\) is quasi-compact, the following are equivalent.
\begin{enumerate}
\item Global \(\Ext^2(G,W(P))\) vanishes for all \(G,P\) as above.
\item Every fibre \(S_\ell=S\times_{\Spec\Z}\Spec\F_\ell\) for
a prime \(\ell\ge p\) is affine.
\item Global \(\Ext^i(G,W(P))\) vanishes for all \(G,P\) as above
and all \(1<i<d\).
\end{enumerate}
These assertions also hold on the big Zariski and big \'etale sites.
\end{theorem}

Breen's general theorem \cite[p.~339]{B75} treats the \'etale
sheafification of fppf Ext with smooth quasi-projective targets
and assumes that primes below \(p\) act invertibly on \(G\).
Here the base supplies the invertibility on \(W(P)\).

\subsection{The chains and the edge}
We include \(p=2\) in this construction. For \(n>d\), let
\(A(B)\) be the reduced integral chains of \(K(B,n)\) shifted
down by \(n\), for an abelian sheaf \(B\). Write
\(\HH^i(A(B),N)\) for degree \(i\) of derived Hom into \(N\),
so the unshifted reduced cohomology degree is \(n+i\).
By Cartan's stable integral homology calculation
\cite[\S6, Theorem 2, p.~11-11]{Cartan}, \(H_0A(B)=B\)
and for \(0<j<d\) the only primary summands of \(H_jA(B)\)
are killed by primes below \(p\). In degree \(d\) the \(p\)-part
is \(B/pB\). Indeed, for a prime \(\ell\) the first positive
stable degree of a summand \(B/\ell B\) is \(2\ell-2\),
with multiplicity one there, and the summands from \(B[\ell]\)
start later. One can apply the calculation sectionwise and sheafify
since the constructions use finite products and free abelian sheaves.
We fix the natural identification of the first \(p\)-summand,
using the same generator throughout.

In the universal coefficient spectral sequence
\begin{equation}\label{uc}
 E_2^{a,b}=\Ext^a(H_bA(B),N)
 \ \Longrightarrow\ \HH^{a+b}(A(B),N),
\end{equation}
the rows \(0<b<d\) vanish if \((p-1)!\) acts invertibly on \(N\).
Indeed a prime killing the first variable kills Ext and acts
invertibly through the second variable. Thus \(\Ext^i(B,N)\)
maps isomorphically to the abutment for \(i<d\), and we have
\begin{equation}\label{edge}
\begin{aligned}
 0\longrightarrow\Ext^d(B,N)&\longrightarrow\HH^d(A(B),N)
 \xrightarrow{e} \Hom(B/pB,N)\\
 &\xrightarrow{\ \partial\ }\Ext^{d+1}(B,N).
\end{aligned}
\end{equation}
Here \(e\) evaluates on homology and \(\partial=d_{d+1}^{0,d}\).
Equivalently one takes the connecting map of the truncation
of \(A(B)\) through degree \(d\). The intervening summands
give zero upon applying derived Hom into \(N\). See Breen
\cite[pp.~341--344, (1.4)]{B75} and
\cite[\S7.9, (7.9.2), p.~136]{B94}. Reduction removes cohomology
pulled back from the final object.

For \(S=\Spec R\), \(P=\widetilde L\) and \(G\) affine over \(S\),
the abutment with \(B=G,\ N=W(P)\) is the cohomology of
\begin{equation}\label{poly}
 C^j(G,L)=\ker\bigl(\OO(G^{m_j})\longrightarrow R\bigr)
             \otimes_R L,\qquad m_j=\binom{n+j}{n}.
\end{equation}
Indeed the simplicial degree \(n+j\) has one copy of \(G\) for each
order-preserving surjection \([n+j]\twoheadrightarrow[n]\).
The differential is the alternating sum of pullbacks by faces.
The kernel in \eqref{poly} is split off by the zero section.
Evaluation of \(W(P)\) on these affine powers has no higher
cohomology by \cite[Tags 03P2 and 01XB]{Stacks}. The spectral
sequence from the individual chain terms therefore has just
this row at its first page. All three topologies give the same
complex.

\subsection{Proof of Theorem~\ref{van}}
For finite locally free \(G\), \(C^\bullet(G,R)\) consists of
finite projective modules and commutes termwise with arbitrary
base change. Over an algebraic closure of any residue field,
\eqref{uc} identifies its cohomology below \(d\) with Ext into
\(\Ga\). This vanishes for \(1<i<d\) by Breen
\cite[Proposition 1, p.~347]{B75}, since the residue characteristic
is zero or at least \(p\).

Here is why arbitrary \(L\) is allowed. At each local ring, consider
the three free terms \(U\to V\to W\) around degree \(i\).
Over the residue field they are exact at \(V\) by faithful field
extension. Lift a basis of the incoming image to images in \(V\)
of elements of \(U\), then complete to a basis of \(V\) by lifting
a complementary basis. The latter vectors have linearly independent
images in \(W\) modulo the maximal ideal, so their images extend to
a basis of \(W\). The composite is zero. This splits exactness
at \(V\), which therefore survives tensoring with \(L\).
This proves affine vanishing. Applied on affine opens of every
\(S\)-scheme it also gives sheaf vanishing.

For global Ext, resolve \(W(P)\) by injectives \(J^\bullet\) and
use on the small Zariski site the complex
\[
 U\longmapsto\Hom_{U}(G_U,J^\bullet|_U),
\]
where the Hom on the right is on the chosen big site over \(U\).
Restriction preserves injectives by exactness of extension by zero
\cite[\S21.20, Tag 08FH]{Stacks}. Each term is flasque since,
for an open \(V\subset U\), extension by zero of \(G_V\) maps
monomorphically to \(G_U\). Consequently the hypercohomology of
this complex gives global Ext. Its cohomology sheaves \(\cE^j\)
for \(j<d\) are quasi-coherent, since on affine opens the calculation
\eqref{poly} commutes with localization, and only \(\cE^0,\cE^1\)
can be nonzero in this range. For example, the precise low-degree
sequence on \(S\) is
\[
\begin{aligned}
 H^0(S,\cE^1)&\xrightarrow{d_2}H^2(S,\cE^0)
 \longrightarrow\Ext^2(G,W(P))\\
 &\longrightarrow H^1(S,\cE^1)
 \xrightarrow{d_2}H^3(S,\cE^0).
\end{aligned}
\]

Suppose \(S\) is quasi-compact and (2) holds. The rank of \(G\)
takes only finitely many values. Their product kills \(G\)
by Deligne's annihilation theorem \cite[p.~4]{TO}, hence kills
\(\cE^0,\cE^1\). Filter each of these sheaves by multiplying
successively by the prime factors of the product. A quotient
killed by \(\ell\) is the direct image of a quasi-coherent
module on \(S_\ell\), which is affine or empty. It has no higher
cohomology. The two sheaves therefore have no higher cohomology,
proving (3). Clearly (3) implies (1).

Conversely the resolution of the constant cyclic group by
\(\Z\xrightarrow{\ell}\Z\) and quasi-coherent comparison give
\begin{equation}\label{cyclic}
 0\to H^1(S,P)/\ell\to\Ext^2(\Z/\ell,W(P))
    \to H^2(S,P)[\ell]\to0 .
\end{equation}
Take \(P\) to be the direct image of any quasi-coherent ideal
on \(S_\ell\). By (1) its first cohomology vanishes. The fibre
is quasi-compact, so Serre's criterion \cite[Tag 01XF]{Stacks}
proves (2). \hfill\(\square\)

For instance on \(S=\PP^1_{\Z[1/2]}\) one obtains
\(\Ext^2(\Z/3,W(\OO(-2)))=\F_3\) by \eqref{cyclic} and
\cite[\S30.8, Tag 01XS]{Stacks}.

\paragraph{The deformation group.}
Suppose \(S_0\subset S\subset S'\) are closed subschemes with
\(S'\) affine. Let \(J\subset K\) define \(S,S_0\) in \(S'\),
with \(JK=0\), and let \(p^a\OO_{S_0}=0\) for \(a\ge1\)
and odd \(p\). For a truncated Barsotti--Tate group of level
\(m\ge a\) on \(S\), write \(G_0\) for its restriction to \(S_0\).
Illusie's obstruction group for lifting to \(S'\) identifies
on the big Zariski site with
\[
 \Ext^2_{\Z}\bigl(G_0,W(t_{G_0}\otimes_{\OO_{S_0}}J)\bigr)
\]
by \cite[\S3.0, Proposition 3.2(a), (4.1.3) and \S4.5,
pp.~166--172]{Ill}. Here \(t_{G_0}\) is the tangent module
and \(J\) is an \(\OO_{S_0}\)-module because \(KJ=0\).
Theorem~\ref{van} with prime \(3\) kills this group directly.
Illusie already proves lifting in Theorem 4.4(a) and notes the
odd-prime consequence of Breen over a field in Remark 4.6(a),
p.~178. For the distinction between the truncated co-Lie
comparison and the deformation problem with equivariant
coefficients, see also \cite[Proposition 5.8 and Theorem 5.9,
pp.~307--308]{Tome}. The point here is direct vanishing for the indicated
affine base and arbitrary \(J\).

\section{The exceptional edge for groups of additive type}

Let \(S\) now have characteristic \(p>0\), including \(p=2\).
Let \(G\) be finite locally free of additive type, meaning that
Zariski locally it embeds as a closed subgroup of a power of \(\Ga\).
Write \(B\) for its coordinate algebra over \(S\), \(D=\Prim B\)
for the module of primitive functions, and \(D^{(p)}=F_S^*D\)
for pullback by absolute Frobenius. The map we need is
\begin{equation}\label{F}
 \Phi:D^{(p)}\longrightarrow D,\qquad 1\otimes x\longmapsto x^p .
\end{equation}
We denote \(\Phi\otimes 1_P\) by \(\Phi_P\).
The classical description of finite groups of additive type
\cite[Definition 3.10 and Theorem 3.13, pp.~357--358]{Pog}
gives \(D\) finite locally free and
\[
 B=\Sym D/(x^p-\Phi(1\otimes x):x\in D).
\]
Conversely any such \(D,\Phi\) give a group of this type.
For a local basis \(x_1,\dots,x_r\) of \(D\), the monomials with
each exponent \(<p\) form a basis of \(B\).

\begin{theorem}\label{boundary}
Suppose \(S\) is affine and \(P\) is quasi-coherent.
With \(d=2p-2\), the sequence \eqref{edge} for
\(G,W(P)\) identifies with
\begin{equation}\label{exact}
\begin{aligned}
 0\longrightarrow\Ext^d(G,W(P))&\longrightarrow
   \Gamma(S,D^{(p)}\otimes P)\\
 &\xrightarrow{\Gamma(\Phi_P)}\Gamma(S,D\otimes P)
   \xrightarrow{\ \partial\ }\Ext^{d+1}(G,W(P)).
\end{aligned}
\end{equation}
Here \(\partial\) is transgression. Under the natural identification
\[
  \Ext^1(G,W(P))=\Gamma(S,D^{(p)}\otimes P),
\]
the same map \(\Gamma(\Phi_P)\) sends an extension to multiplication
by \(p\) on lifts.
\end{theorem}

The last phrase means the following. Both end terms of
\(0\to W(P)\to E\to G\to0\) are killed by \(p\), so
\([p]_E\) factors uniquely through a map \(G\to W(P)\).
All three identifications with sections in the theorem are
compatible with restriction to affine opens.

\begin{proof}
We first compare cochains for different \(G\) in a basis.
The comparison forgets \(\Phi\). To recover it we compute how
two classes of polynomial degree \(p\) act on sections.

\smallskip
\noindent\emph{The complex in a basis.}
Suppose \(S=\Spec R\), \(P=\widetilde L\) and \(D\) has
the basis above. In each simplicial degree write the functions
in \eqref{poly} in the monomial basis, one set of variables for
each copy of \(G\). A face replaces each block of output
coordinates by a sum of input blocks. Crucially, distinct sums
use disjoint blocks. An input labelled by a surjection contributes
only to the label obtained by composing with the face injection,
and vanishes if this composite is no longer surjective.
Thus no exponent reaches \(p\) under pullback. This is the
degree bound behind the substitutions of Breen
\cite[pp.~342--343, 348--349]{B75}.

In particular the entire complex in this basis is identical
to the one for the constant group \((\Z/p)^r\), where
\(x_i^p=x_i\). It is the complex over \(\F_p\) of reduced
\(\F_p\)-valued cochains on \(K(\F_p^r,n)\), shifted as before,
tensored over \(\F_p\) with \(L\). The cochains of polynomial
degree \(w\) form a subcomplex for every \(w\).
For the constant group, Ext into \(W(P)\) above degree one
vanishes by affine acyclicity and the length one constant
resolution. Consequently \eqref{edge} for the constant group
identifies \(\HH^d\) with \(L^r\) by evaluation on homology.
In degrees zero and one the same resolution gives \(L^r\)
in each degree. In all three degrees restriction to the \(r\)
coordinate copies of \(\Z/p\) in this constant model detects
and separates the classes. These coordinate copies need not
be subgroups of the original \(G\).

\smallskip
\noindent\emph{The class in degree \(d\).}
Over \(\F_p\) take the operation \(P^1\) for odd \(p\), or
\(\Sq^2\) for \(p=2\), on the fundamental class of \(K(\Ga,n)\).
We need just two properties. It has polynomial degree \(p\),
and restriction along \(\Z/p\hookrightarrow\Ga\) gives the
corresponding nonzero classical operation. See Breen
\cite[Theorems 3.8--3.9, p.~80, Remark 4.5(b) and
(4.9)--(4.10), pp.~87--88]{B78}. The inequalities for excess
hold since \(n>d\). This uses operations on cochains, independently
of the calculation of Ext in \(\F_p\)-module sheaves.

Choose a homogeneous representative of degree \(p\). We may
remove its pure powers \(X_i^p\). Indeed their span and the span
of the remaining monomials are complementary subcomplexes,
by disjointness and the Frobenius identity. The pure-power
complex over \(\F_p\) is the linear cochain complex by
\(X_i^p\leftrightarrow X_i\), and the latter is acyclic in
positive shifted degrees by Dold--Kan. Normalize the resulting
cocycle \(u\) by a scalar in \(\F_p^\times\) so its edge on
\(\Z/p\) is the inclusion. Since \(u\) has each exponent \(<p\),
the comparison just proved shows that the classes \(u(x_i)\),
with coefficients in \(L\), give the \(r\) copies of \(L\)
in degree \(d\).

For \(x=\sum b_i x_i\) one has
\[
 [u(x)]=\sum b_i^p [u(x_i)] .
\]
Indeed substitution is linear within each input block, of
degree \(<p\) in that block for each monomial of \(u\).
It therefore requires no reduction. Restrict in the constant
model to its coordinate copies of \(\Z/p\) and use homogeneity.
This proves precisely the transition law for \(D^{(p)}\).
Degree zero similarly gives \(D\otimes P\) by the linear
coordinates. These descriptions glue on arbitrary affine \(S\),
since the cohomology in \eqref{poly} commutes with localization.

To evaluate \(e\), let \(g\) be a section of \(G\) over an affine
\(S\)-scheme and pull back by \(1\mapsto g\) from \(\Z/p\)
over that scheme. The cochain for \(u(x)\) restricts to
\(x(g)^p u\) on the constant group. By normalization and
naturality of homology, \(e[u(x)](g)=x(g)^p\).
Taking the universal section on \(G\) already determines the
map. This proves \eqref{exact}.

\smallskip
\noindent\emph{Degree one.}
Here an elementary cocycle gives the transition law and the map
at once. Recall the length two Witt cocycle
\[
 c(X,Y)=\frac{X^p+Y^p-(X+Y)^p}{p},
\]
formed integrally before reduction. For comparison, the
additive-group calculation and its use for subgroups of
\(\Ga\) appear in \cite[Lemma 4.42, (4.30) and
Proposition 4.44, pp.~168--170]{Tome}. We give the argument
for \(G\) and \(P\) here.

An extension is a \(W(P)\)-torsor on the affine scheme \(G\),
hence has a section, which we can normalize at zero. Its
group law is given by a normalized symmetric two-cocycle,
modulo coboundaries from changes of section. These equations
also use only disjoint sums in each substitution, for instance
\[
 c(X,Y)+c(X+Y,Z)=c(Y,Z)+c(X,Y+Z).
\]
Thus the same monomial comparison works for this description
of extensions. For the constant group, multiplication by \(p\)
on lifts identifies \(\Ext^1\) with \(L^r\) by the cyclic
resolution. The classes \(c(x_i,y_i)\) give its standard
coordinates, since
\(\sum_{j=0}^{p-1} c(jX,X)=(1-p^{p-1})X^p\)
before reduction. Their transition law is again \(b_i^p\)
by the coordinate test, and on \(G\) the displayed sum gives
exactly \(x_i^p\). This proves the assertion for \(\Ext^1\).
\end{proof}

The calculation can be summarized on an affine base by the
commutative diagram
\begin{equation}\label{diagram}
\begin{array}{ccc}
 \Ext^1(G,W(P)) &\xrightarrow{\quad [p]\text{ on lifts}\quad}&
       \Hom(G,W(P))\\
 \big\downarrow\rlap{\(\scriptstyle\sim\)} &&\big\Vert\\
 \HH^d(A(G),W(P))&\xrightarrow{\hspace{1.7em}e\hspace{1.7em}}&
       \Hom(G,W(P))\\
 \big\downarrow\rlap{\(\scriptstyle\sim\)} &&
       \big\downarrow\rlap{\(\scriptstyle\sim\)}\\
 \Gamma(S,D^{(p)}\otimes P)&\xrightarrow{\hspace{1em}\Gamma(\Phi_P)\hspace{1em}}&
       \Gamma(S,D\otimes P).
\end{array}
\end{equation}
For \(G=\alpha_p\) over affine \(S\), \(\Phi=0\) and
\(\Ext^d(\alpha_p,W(P))=\Gamma(S,P)\). With \(P=\OO_S\)
over a field this recovers the nonvanishing in
\cite[Remark 3, p.~340]{B75}.
For a non-affine base, any global class in either group on the
left of the first two rows still gives a global section of
\(D^{(p)}\otimes P\), by restriction to affine opens and gluing.
Its image on the right must therefore lift \emph{on global sections}.

The bottom row has a cotangent interpretation. For the identity
section \(z\), put \(\ell_G=\mathbf Lz^*L_{G/S}\).
The presentation in the proof of
\cite[Proposition 4.180, p.~262]{Tome}, with its \(H,L,\rho\)
equal to our \(G,D,\Phi\), gives
\[
 \ell_G\otimes^{\mathbf L}P\simeq
 [D^{(p)}\otimes P\xrightarrow{\Phi_P}D\otimes P]
 \quad\text{in degrees }-1,0 .
\]
Indeed, locally map \(R[t_1,\ldots,t_r]\) to \(R[x_1,\ldots,x_r]\)
by \(t_i\mapsto\Phi(1\otimes x_i)-x_i^p\). This extension
is free on \(x^\beta\) with all \(\beta_i<p\), since the
images of \(t^\alpha x^\beta\) have distinct leading terms
\(\pm x^{p\alpha+\beta}\) exhausting the monomials.
Thus the equations form a regular sequence by flat base change
from the coordinate sequence \(t_i\). Their conormal generators
at zero identify with \(D^{(p)}\) by the global relation map,
and their linear parts give \(\Phi\). Theorem~\ref{boundary}
identifies that differential on sections with the exceptional edge.

\section{Which self-symmetries occur?}

\begin{lemma}\label{moore}
On any topos, a Picard stack with invariants \(M,N,q\) yields
an extension of abelian sheaves
\[
 0\longrightarrow N/2N\longrightarrow E\longrightarrow M[2]
       \longrightarrow0
\]
in which doubling on lifts is the composite
\(M[2]\hookrightarrow M\xrightarrow{q} {}_2N\to N/2N\).
\end{lemma}

This is the sheaf counterpart of the exact extended
\(\eta\)-diagram for a stable one-type. In Strickland's notation
\cite[Definitions 3.1--3.3, Lemma 3.5 and Corollary 4.3]{Str},
the groups \(A,B,C\) are \(M,E,N\), and \(\eta=q\).
We give a direct construction because the extension must be
functorial under restriction.

\begin{proof}
In a fibre take isomorphism classes of pairs
\((X,\alpha:X+X\xrightarrow{\sim}0)\), with isomorphisms
\(u:X\to X'\) satisfying \(\alpha'(u+u)=\alpha\).
To add pairs, interchange the middle summands of \(X+Y+X+Y\)
and apply \(\alpha+\beta\). Symmetric monoidal coherence gives
an associative commutative law on classes. For three pairs,
both bracketings gather the two copies of each object in the
same order. Interchanging pairs exchanges the two gathered
blocks, compatibly with the symmetry of \(0+0\).
Forgetting the trivialization surjects onto the two-torsion
of the group of object classes. Its kernel is the automorphism
group of the unit modulo doubles, since changing a chosen
identification \(X\simeq0\) changes the trivialization by twice
an automorphism. This also proves the monoid is a group,
by lifting an inverse and correcting in the kernel.

For twice \((X,\alpha)\), identify \(X+X\) with zero by
\(\alpha\). The two trivializations of its double differ by the
single middle transposition on \(X+X+X+X\), hence by \(q(X)\)
modulo doubles. Symmetric monoidal functors preserve these
constructions and monoidally isomorphic functors give identical
maps on classes. We thus have a sequence of presheaves.
Exact sheafification gives the asserted sequence and doubling
formula, since \(\pi_0\) is the sheafification of object classes.
\end{proof}

\begin{theorem}\label{sym}
Suppose \(S\) has characteristic two, \(G/S\) is finite locally
free of additive type and \(P\) is quasi-coherent. For affine \(S\)
the following conditions on \(q:G\to W(P)\) are equivalent.
\begin{enumerate}
\item \(q\) is the self-symmetry of a Picard stack with
\(\pi_0=G,\ \pi_1=W(P)\).
\item \(q\in\im\Gamma(\Phi_P)\).
\item \(\partial(q)=0\) in \(\Ext^3(G,W(P))\).
\end{enumerate}
On arbitrary \(S\), (1) and (3) each imply (2).
We make no sufficiency assertion for (2) on a non-affine base.
\end{theorem}

\begin{proof}
By Lemma~\ref{moore}, (1) gives an extension with doubling
\(q\). By \eqref{edge}, (3) gives a class mapping to \(q\)
under \(e\). Thus \eqref{diagram} and the gluing observation
give both implications to (2), and \eqref{exact} gives the
converse to (3) in the affine case.

On an affine base write a lift of \(q\) as a finite sum
\(\sum_i(1\otimes x_i)\otimes m_i\) for global primitive
functions \(x_i\) and sections \(m_i\) of \(P\).
The symmetric biadditive pairing
\[
 b(g,h)=\sum_i x_i(g)x_i(h)m_i
\]
has diagonal \(q\). Take the split stack \(G\times BW(P)\),
where the second factor classifies \(W(P)\)-torsors. Translate
the usual swap on the contracted sum of torsors by \(b(g,h)\).
Biadditivity gives the two hexagons and symmetry follows from
\(b(g,h)+b(h,g)=0\). The ordinary swap of a torsor with
itself is the identity, as one sees after trivialization.
This proves (1).
\end{proof}

\paragraph{A global obstruction on the projective line.}
On \(S=\PP^1_{\F_2}\) with homogeneous coordinates \(s,t\),
take \(P=\OO_S\) and
\[
 D=\OO_S\oplus\OO_S(-1)^{\oplus2},\qquad
 \Phi:\OO_S\oplus\OO_S(-2)^{\oplus2}\longrightarrow D,\qquad
 (a,b,c)\longmapsto(s^2b+t^2c,0,0).
\]
The associated \(G\) has rank \(2^3\). Take the primitive
\(q=(1,0,0)\), regarded as a homomorphism \(G\to\Ga\).
On \(s\ne0\) and \(t\ne0\) it lifts via \(s^{-2}\) in the
second summand and \(t^{-2}\) in the third, respectively.
But \(\Gamma(\Phi)=0\) since
\(H^0(S,\OO_S(-2))=0\). By Theorem~\ref{sym} it is locally
realizable on these two opens, has nonzero global
\(\partial(q)\), and cannot occur globally.

\paragraph{The additive group.}
For comparison, over an affine \(\F_2\)-scheme the possible
self-symmetries \(\Ga\to\Ga\) are exactly the additive
polynomials with zero linear term. Indeed the extension of
Lemma~\ref{moore} is a trivial torsor over the affine line.
In a normalized section its doubling is \(c(X,X)\) for
a polynomial cocycle vanishing on both axes. Hence the
linear term vanishes. Conversely an additive polynomial is
\(\sum a_i X^{2^i}\) by the binomial criterion
\cite[Proposition 3.9]{Pog}, and if \(a_0=0\) use the
pairing \(\sum_{i\ge1}a_i(XY)^{2^{i-1}}\) as above.

\section{The universal differential on three vector spaces}

Hua asks specifically for the value on the universal
\(\F_2\)-vector space or on the universal mod two quotient
\cite[p.~450]{Hua}. The classifying topos of \(\F_2\)-vector spaces is
the topos of covariant functors on finite-dimensional
\(\F_2\)-spaces. That Grothendieck's claim fails there is a result of
Danilaitis \cite{Dan}. We compute the differential after restriction
to a small category.

Write \(k=\F_2\), \(V=k^2\), and let
\(\mathcal C\) be the full category on \(0,k,V\) with all
linear maps. We use the topos of \emph{covariant} set-valued
functors on \(\mathcal C\). Its abelian sheaves are ordinary
functors to abelian groups, without any additivity requirement.
Let \(I\) be the inclusion into abelian groups.

The identity of \(I\) cannot be realized. Indeed, by
Lemma~\ref{moore} we would have an extension of \(I\) by \(I\)
whose middle functor \(E\) has doubling equal to the identity
from quotient to kernel. Strickland's splitting argument
\cite[Proposition 3.8 and Lemma 3.9, p.~6]{Str} already
precludes this. Explicitly, \(E(0)=0\), and the projections
give \(E(V)\simeq E(k)^2\) by the isomorphism on both ends
of the extension. The inclusions are then the usual inclusions.
Thus \(E\) takes the diagonal and codiagonal to the diagonal
and addition. Their composite on \(k\) is zero, forcing
\(2E(k)=0\).

To distinguish the transgression from the other nonzero
classes in its target, we compute two coordinates.

\begin{theorem}\label{univ}
In the above category,
\[
 \Ext^1(I,I)=\Ext^2(I,I)=0,\qquad
 \Ext^3(I,I)\simeq k^2 .
\]
In the coordinates defined below, the differential
\(d_3^{0,2}\) in \eqref{uc} for \(n=3\) takes
\(\mathrm{id}_I\) to \((1,1)\).
Consequently this differential is nonzero on the identity
in the topos of covariant functors on finite-dimensional
\(k\)-spaces, and on the quotient \(U\to U/2U\) in the
topos of covariant functors on finitely presented abelian
groups, with \(U\) the underlying group functor. In the latter
case the quotient corresponds to \(\mathrm{id}_{U/2U}\)
in \(\Hom(U/2U,U/2U)\).
\end{theorem}

\begin{proof}
We compute the target by a short projective presentation.
To find the element in that target we use the threefold bar
construction, in which a square of four entries records the
interchange of two additions.

\smallskip
\noindent\emph{The two coordinates.}
It suffices to work with functors vanishing at zero.
Indeed every functor splits naturally as its constant part at
zero and a reduced functor, with no maps across the two factors.
Let \(P_0(W)\) be free abelian on the nonzero elements of \(W\),
and \(P_1(W)\) free on pairs \([a,b]\) of nonzero elements.
Symbols involving a zero entry are understood to vanish.
Both are projective. The first is reduced free representable
at \(k\). The second is a summand of the free representable
at \(V\), obtained by applying the product of the complementary
idempotents to the two operations of setting one coordinate
equal to zero. Write
\begin{equation}\label{pres}
 0\to L\to P_1\xrightarrow{\delta}P_0\to I\to0,
 \qquad \delta[a,b]=[a]+[b]-[a+b].
\end{equation}
This is exact by the presentation of addition.
Every natural map \(P_1\to I\) vanishes. The two projections
and their sum on \(V\) force its value on \(k\) to be an
additive function of the pair, which vanishes on both axes.
The projections then give zero on \(V\). Also \(L(k)=0\)
since \(\delta(k)\) is multiplication by \(2\), so
\(\Hom(L,I)=0\). These facts give the stated vanishings and
\(\Ext^3(I,I)\simeq\Ext^1(L,I)\).

Let \(J(W)\) consist of functions \(W^*\to k\) vanishing at
zero, with maps by precomposition with duals. In
\[
 0\to I\longrightarrow J\longrightarrow T\to0
\]
the first arrow is evaluation, and \(T\) is supported on \(V\),
where it is \(k\) via the sum of the three nonzero values.
The functor \(J\) is the value at \(k\) of the exact right
adjoint to evaluation at the object \(k\). Indeed for any
abelian group of values the same formula works, by evaluating
a natural map at the identity of \(k\). This right adjoint
preserves injectives since evaluation is exact. Hence
\(\Ext^i(L,J)=\Ext^i_{\Z}(L(k),k)=0\) for all \(i\), and
\begin{equation}\label{coordinates}
 \Ext^1(L,I)\simeq\Hom(L,T)=\Hom_{\Gamma}(L(V),k),
 \qquad \Gamma=\GL(V).
\end{equation}
Here all singular maps factor through \(k\) or zero.

Fix an ordered basis \(x,y\) of \(V\).
Projection to the six off-diagonal coordinates identifies
\(L(V)\) with the lattice of even augmentation in \(\Z[\Gamma]\),
where \(g\) corresponds to \([gx,gy]\). Indeed, modulo two
the image of every off-diagonal pair under \(\delta\) is
the sum of the three basis elements of \(P_0(V)\), and a
diagonal pair maps to twice a basis element. Thus precisely
the combinations of even augmentation admit a unique correction
by diagonal pairs.

For an invariant functional \(f\) take the coordinates
\[
                  f(2\cdot 1),\qquad f(\tau-1),
\]
where \(\tau\) interchanges \(x,y\). They determine \(f\),
since \(g\mapsto f(g-1)\) is a homomorphism
\(\Gamma\simeq\mathfrak S_3\to k\). Both coordinates are
independent. Half the augmentation modulo two gives the first
functional, and the sum modulo two of the coefficients at odd
permutations gives the second. The latter is invariant since
the two parity classes have equal sums modulo two on this lattice.

\smallskip
\noindent\emph{The class.}
Use the trisimplicial abelian group with terms \(W^{abc}\)
in tridegree \((a,b,c)\), with bar faces in each direction
(delete an end slice or add adjacent slices) and degeneracies
inserting zero slices. Take reduced free integral chains,
normalize in each direction and totalize, shifting down by
three. Denote the result by \(C\).

Here is the comparison needed for the differential, including
its naturality in \(W\). Before taking free chains, normalization
in one direction leaves only degree one in that direction.
Indeed every tuple of length at least two in the bar group
is a sum of tuples with a zero entry, hence is degenerate
in the abelian normalization. Iterating gives \(W\) in degree
three. The Eilenberg--Zilber comparison from normalized
diagonal chains to the total normalized complex and Dold--Kan
therefore give a natural weak equivalence from the diagonal
simplicial abelian group to \(K(W,3)\). Reduced free chains
preserve this homology equivalence of spaces, and a second
Eilenberg--Zilber comparison, now on the free chains, gives
a natural zigzag of quasi-isomorphisms from \(C\) to \(A(I)\).
For the comparison and the normalization splittings see
\cite[I, \S\S1.2.2 and 1.3.1--1.3.5]{IllCot}.
All comparisons are objectwise quasi-isomorphisms of diagrams.
In particular \(H_0C=I,\ H_1C=0,\ H_2C=I\), with no choice
of automorphism since \(\operatorname{End}(I)=k\).

We have \(C_0=P_0\), and \(C_1\) consists of three copies
of \(P_1\) with differential \(\delta\), after choosing signs.
In \(C_2\) there are triples in one direction and squares in
each pair of directions. A square with an entire zero row or
column vanishes. For a chosen pair of directions write \(h,v\)
for the corresponding summands of \(C_1\). With a choice of
orientation the square boundary is
\begin{equation}\label{square}
\begin{aligned}
 \partial_C\begin{pmatrix}a&b\\ c&e\end{pmatrix}
 ={}&[a,b]_h+[c,e]_h-[a+c,b+e]_h\\
 &-[a,c]_v-[b,e]_v+[a+b,c+e]_v .
\end{aligned}
\end{equation}

Define \(\theta:C_2\to J\) by zero on triples and, on every
square, by
\[
       \theta\begin{pmatrix}a&b\\c&e\end{pmatrix}(\lambda)
          =\lambda(b)\lambda(c).
\]
This is a cocycle. In tridegrees permuting \((4,1,1)\)
it vanishes on all faces. For \((3,2,1)\) and its permutations
the assertion is the bar cocycle identity for a bilinear form
on the rows or columns, since the other faces are triples.
For \((2,2,2)\) each direction contributes the cross terms
from adding two slices. Label the vertices by three bits.
Only products at complementary vertices occur. Such a product
appears once for each pair of bit positions in which a vertex
has unequal bits, hence zero or twice. This proves cancellation.

On \(k\) the difference between the antidiagonal and diagonal
squares with two entries \(1\) is a cycle by \eqref{square},
and \(\theta\) takes value \(1\) on it at the identity.
Thus on \(H_2C\) the induced map is \(I\hookrightarrow J\),
by the adjunction above.

The differential in question is represented by the splice
\[
 0\to I\to C_2/\im\partial_{C,3}\longrightarrow
 C_1\longrightarrow C_0\longrightarrow I\to0 .
\]
Indeed this is the connecting morphism of the two-stage
truncation in \eqref{edge}. Compare \eqref{pres} to its last
two terms by putting \(P_1\) in the \(h\) summand and using
the identity on \(P_0\). Under dimension shifting, the
extension in \(\Ext^1(L,I)\) is therefore obtained by pulling
back \(C_2/\im\partial_{C,3}\to\ker(C_1\to C_0)\) to \(L\).
Since \(\theta\) extends \(I\hookrightarrow J\), the inverse
connecting isomorphism \eqref{coordinates} takes it to
the following functional. For \(l\in L(V)\), fill \(l_h\)
by a chain of squares and triples, apply \(\theta\), and sum
over nonzero \(\lambda\in V^*\). Two fillings differ by a
cycle, whose image in \(T\) is zero.

On one square the sum is \(\det(b,c)\) in our basis, by
expanding the three products. For \(\tau-1\) use the
diagonal square with \(a=x,e=y\) minus the antidiagonal square
with \(b=x,c=y\). Its boundary is
\([y,x]_h-[x,y]_h\), and the value is \(1\).
For \(2\cdot1\) the corrected element of \(L(V)\) is
\[
 2[x,y]-[x,x]-[y,y]+[x+y,x+y].
\]
Use the square with both rows \((x,y)\). By \eqref{square}
its last three terms are in the \(v\) summand. Transfer them
to \(h\) by adding signed diagonal squares with equal diagonal
entries, whose determinants in the formula are zero.
The original square gives \(\det(y,x)=1\). This proves
the asserted value.

Finally restriction of functors to \(\mathcal C\) is exact
and preserves the chain construction and its truncation.
Both universal classes therefore restrict to the computed
one, proving the last assertions.
\end{proof}

\end{document}